\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A mean-energy crossover for double-null stress averages},pdfauthor={Lin Tao}}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\om}{\omega}
\newcommand{\av}[1]{\langle #1\rangle}
\newtheorem{theorem}{Theorem}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A mean-energy crossover for\\[3pt] double-null stress averages\par}
\vspace{12pt}
{\large Lin Tao}\\[3pt]
Independent Researcher, Shanghai, China\\
\small \href{mailto:teller.lin@outlook.com}{\texttt{teller.lin@outlook.com}}
\quad ORCID \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}
\end{center}
\begin{abstract}
We study two regimes of a vacuum-subtracted double-null stress
average for a four-dimensional massive free scalar. At fixed mean
laboratory energy the leading negative term has an explicit coefficient multiplying the
inverse square root of the shrinking null width, with bounded additive
error. At an energy cap inversely proportional to that width, the scaled
infimum instead converges to a width-independent variational problem
retaining both Wick kernels. Its small-budget coefficient agrees with the
fixed-energy law, including in a joint limit. A correlation witness shows
that no finite scaled cap reaches the unrestricted bottom.
\end{abstract}

\section{Observable and result}
Use natural units and Minkowski coordinates $u=t-z$, $v=t+z$.
For a real minimally coupled free scalar of mass $m>0$ the component
$T_{uu}$ is $(\partial_u\phi)^2$, with
$\partial_u=(\partial_t-\partial_z)/2$. Put
\[
 h(s)=Z^{-1}\begin{cases}
 \exp[-1/(1-s^2)]& |s|<1,\\
 0& |s|\ge1,
 \end{cases}
 \qquad h_d(s)=d^{-1}h(s/d),
 \qquad F(k)=\int_{\mathbb R}h(s)e^{-iks}\,\dd s ,
\]
where $Z$ gives unit integral. Both $h$ and $\sqrt h$ are smooth.
The transform $F$ is real, even and rapidly decreasing, with $|F|\le F(0)=1$.
For $0<\e<L$ consider
\begin{equation}\label{obs}
 \av{Q_\e}_\rho=\int_{\mathbb R^2}h_L(u)h_\e(v)
 \av{:(\partial_u\phi)^2:(u,v,\mathbf 0)}_\rho\,\dd u\,\dd v .
\end{equation}
Normal ordering uses the Minkowski vacuum. There is no transverse average.
Let $M_\e(E)$ be the infimum of \eqref{obs} over normal Hadamard states
in vacuum Fock space with $\operatorname{Tr}(\rho H)\le E$, where
$H=\mathrm d\Gamma(\om)$ and $\om_p=(|\mathbf p|^2+m^2)^{1/2}$.
We optimize anew at each width in the same laboratory frame.

\begin{theorem}\label{main}
For fixed $m,L,E>0$, as $\e\downarrow0$,
\begin{equation}\label{answer}
 M_\e(E)=-\frac{2\sqrt{2E C_h}}{L^3\sqrt{\e}}+O_{m,L,E,h}(1),\qquad
 C_h=\frac{\displaystyle\int_0^\infty x^5|F(x)|^2\,\dd x
 \displaystyle\int_0^\infty |F(y)|^2\,\dd y}{30(4\pi^2)^2}.
\end{equation}
\end{theorem}
The coefficient is positive in magnitude by continuity at zero. At $E=0$
the vacuum is the only admissible state and the infimum is zero.

\begin{theorem}[Scaled budget]\label{scaled}
Fix $m,L>0$ and keep the observable, bump and state class of
Theorem~\ref{main}. There is a width-independent variational value
$V(\kappa)$, defined in Section~\ref{crossover-normalization-and-exact-core-relation},
such that for each $\kappa>0$,
\[
 L^3\e M_\e(\kappa/\e)\longrightarrow V(\kappa)\quad(\e\downarrow0).
\]
At zero cost only vacuum contributes. The function is convex and strictly decreasing, with $V(0)=0$ and
$V(\kappa)=-2\sqrt{2C_h\kappa}+o(\sqrt\kappa)$ as $\kappa\downarrow0$.
Along every joint positive limit $\e,\kappa\downarrow0$ the ratio
$L^3\e M_\e(\kappa/\e)/\sqrt\kappa$ tends to $-2\sqrt{2C_h}$.
The unrestricted core bottom $V_\infty=\lim_{\kappa\to\infty}V(\kappa)$
is finite, and $V(\kappa)>V_\infty$ at every finite cap.
\end{theorem}

The two theorems concern the same physical observable, not the same
error estimate. Theorem~\ref{scaled} neither applies the fixed-energy
remainder to a growing cap nor identifies the uncapped core bottom with
infima on different completions.

\section{Two momenta on the mass shell}
Normalize annihilators $b_p$ by the delta function relative to
$\dd\mu_p=\dd^3\mathbf p/[(2\pi)^3 2\om_p]$. Write
\[
 a=(\om_p+p_z)/2,\qquad b=(\om_p-p_z)/2,\qquad
 4ab=m^2+|\mathbf p_\perp|^2 .
\]
Here $b$ without a subscript is a coordinate. To check the measure, start
from $(2\pi)^{-3}\theta(p^0)\delta(p^2-m^2)\dd^4p$ with signature
$(+---)$. The Jacobian of $(p^0,p_z)=(a+b,a-b)$ has magnitude two.
Writing $w=|\mathbf p_\perp|^2$ gives
$\dd^2\mathbf p_\perp=\dd w\,\dd\theta/2$. Integration against
$\delta(4ab-w-m^2)$ therefore yields
\begin{equation}\label{shell}
 \dd\mu_p=(2\pi)^{-3}\dd a\,\dd b\,\dd\theta,\qquad
 a>0,\quad b\ge m^2/(4a),\quad 0\le\theta<2\pi .
\end{equation}
An angle-independent integrand contributes $c=1/(4\pi^2)$ per momentum
after angular integration. No angular symmetry is imposed on the states.

On the sampling plane the annihilation part of the field is
$\int b_p e^{-i(au+bv)}\dd\mu_p$. Use primes for the coordinates of $q$
and put $S=\om_p+\om_q$. Below, momentum integrals include one copy of
$\mu$ per leg. Differentiation and vacuum ordering give the form identity
\begin{align}
 Q_\e&=2\,\mathrm d\Gamma(D)-A-A^\dagger,\qquad
 A=\iint K(p,q)b_pb_q\,\dd\mu_p\dd\mu_q ,\label{wick}\\
 D(p,q)&=aa'F(L(a-a'))F(\e(b-b')), \nonumber\\
 K(p,q)&=aa'F(L(a+a'))F(\e(b+b')). \nonumber
\end{align}
The mixed terms coincide after relabelling. The equal-sign terms carry
the factor $i^2=-1$. For a test wavefunction $w_1$, the form of $D$ is
the average of $|\int a w_1(p)e^{-i(au+bv)}\dd\mu_p|^2$ against
$h_Lh_\e$, hence is nonnegative. Section~\ref{domain} justifies use of
this decomposition for the lower bound on the full state class.

\subsection*{Three integrals}
Define
\begin{equation}\label{integrals}
 I=\iint\frac{K^2}{S},\qquad J=\iint\frac{K^2}{S^2},\qquad
 R=\iint\frac{K^2}{\om_p\om_q},\qquad P=\frac{C_h}{L^6}.
\end{equation}
The vacuum contribution to the pairing estimate will involve $I$.
The other two integrals control trial normalization and the effect of
occupied modes. With $\ell=1+\log(L/\e)$ we will use
\begin{equation}\label{sizes}
 0\le P/\e-I=O(\ell),\qquad 4J\le R=O(\ell^2).
\end{equation}
All implicit constants below may depend on the fixed parameters of
Theorem~\ref{main}.

\newpage
\section{The mass threshold and the shrinking width}
Set $s=a+a'$, $t=a/s$ and $r=b+b'$. The measure
$a^2a'^2\dd a\,\dd a'$ becomes $s^5t^2(1-t)^2\dd s\,\dd t$.
At given $r$ the two inequalities in \eqref{shell} for $b$ and $b'$
leave an interval of length $(r-d)_+$ for $b$, where
\[
 d=\frac{m^2}{4a}+\frac{m^2}{4a'}=\frac{m^2}{4st(1-t)} .
\]
Since $S=s+r$, substitution of $y=\e r$ gives
\begin{align}
 \e I&=c^2\int_0^\infty\!\dd s\int_0^1\!\dd t\,
 s^5t^2(1-t)^2 |F(Ls)|^2
 \int_0^\infty |F(y)|^2\frac{(y-\e d)_+}{y+\e s}\,\dd y .\label{ratio}
\end{align}
Replacing the ratio by one gives $P$, using
$\int_0^1 t^2(1-t)^2\dd t=1/30$ and $x=Ls$. The factor $r-d$
in the allowed length offsets the large total energy in the denominator.
This is why one inverse power of $\e$ remains in $I$.

The replacement is not uniform near the endpoints. To bound its error,
write $\delta=\e/L$. For $0<y<\delta$, the integrated deficit in the
inner integral is at most $\delta$. For $y\ge\delta$ use
\[
 0\le 1-\frac{(y-\e d)_+}{y+\e s}\le\frac{\e(s+d)}{y}.
\]
The deficit over this second interval is at most
\[
 \e(s+d)\left(\log(1/\delta)+
 \int_1^\infty |F(y)|^2\,\frac{\dd y}{y}\right).
\]
The weight multiplying $d$ in \eqref{ratio} leaves
$(m^2/4)s^4t(1-t)|F(Ls)|^2$, integrable over both variables.
The term with $s$ is integrable as well. Dividing by $\e$ proves the
first estimate in \eqref{sizes} without taking a massless limit.

For the second estimate, $S^2\ge4\om_p\om_q$, and
$\om_p\ge(m+b)/2$ since $\om_p\ge m$ and $\om_p\ge b$.
For any fixed $N>3$ rapid decay gives
\[
 |F(\e(b+b'))|^2\le
 C_N(1+\e b)^{-N}(1+\e b')^{-N}.
\]
Extend the two lower limits for the resulting positive majorant to zero.
The $a,a'$ integral is finite by the same change of variables as above.
Each opposite null momentum then contributes at most a constant times
\[
 \int_0^\infty\frac{\dd b}{(m+b)(1+\e b)^N}
 \le \log\big(1+1/(m\e)\big)+1/N ,
\]
by splitting at $1/\e$. This proves \eqref{sizes}. In particular
$R/I=O(\e\ell^2)$, a bound independent of the occupations.

\newpage
\section{Pairing at arbitrary occupation}\label{domain}
We first work on smooth finite-particle vectors with a field regulator
as described below. A purification allows the same computation for a
density matrix, with all field operators acting on the physical factor.
For a unit vector $\Psi$ define
\[
 X_p=\sqrt{\om_p}\,b_p\Psi,\qquad
 Y_p=\int B(p,q)b_q^\dagger\Psi\,\dd\mu_q,\qquad
 B(p,q)=\frac{2\sqrt{\om_p}K(p,q)}{S}.
\]
We suppress the regulator multipliers in these formulas. The integrated
inner product gives $\av A$ up to conjugation. Indeed, the two
annihilators commute and $K$ is symmetric, so the weight $2\om_p/S$
can be replaced in the integral by
\[
 \tfrac12(2\om_p/S+2\om_q/S)=1 .
\]
This choice uses the energy of both legs while keeping the first
integrated squared norm equal to $\av H\le E$.

Commuting one annihilator past one creator and using reality of $B$ gives
\begin{align*}
 \int\|Y_p\|^2\dd\mu_p
 &=\iint B(p,q)^2\,\dd\mu_p\dd\mu_q
 +\int\left\|\int B(p,q)b_q\Psi\,\dd\mu_q\right\|^2\dd\mu_p .
\end{align*}
For the unregulated kernel the first term is
$\iint 4\om_p K^2/S^2=2I$ by exchange symmetry. The second term is at most
\[
 \left(\int\om_q\|b_q\Psi\|^2\dd\mu_q\right)
 \iint \frac{B(p,q)^2}{\om_q}\,\dd\mu_p\dd\mu_q
 \le 4ER ,
\]
since $\om_p^2/S^2\le1$. Cauchy--Schwarz for $X,Y$ and positivity
of the number term imply
\begin{equation}\label{lower}
 \av{Q_\e}_\rho\ge -2\sqrt{E(2I+4ER)}
 \ge -2\sqrt{2EP/\e}-O(\sqrt{\e}\,\ell^2).
\end{equation}
The final estimate follows from \eqref{sizes} by taking the difference
of square roots. No second energy moment enters.

\subsection*{Passage to normal Hadamard states}
Convolve each field separately with the same even, nonnegative, smooth
compactly supported spacetime mollifier of integral one before vacuum
ordering. Each leg gains a real multiplier of modulus at most one.
The Gram form stays positive and $I,R$ still bound the regulated
integrals. For fixed regulator the derivative modes are square integrable
with norms independent of the sampling point. The bounds
$\|b(f)\Psi\|\le\|f\|\|\mathcal N^{1/2}\Psi\|$ and
$\|b^\dagger(f)\Psi\|^2=\|b(f)\Psi\|^2+\|f\|^2\|\Psi\|^2$
give continuity of the quadratic expectations in the energy form norm,
since the particle number satisfies $\mathcal N\le H/m$.
Approximation in that norm extends the estimate with the actual mean
energy to purifications of finite-mean states. For each Hadamard state
the vacuum-subtracted two-point function is smooth. Its convolved
derivatives converge uniformly on the compact sample at fixed $\e$.
Thus \eqref{lower} survives removal of the regulator state by state
before the infimum is taken.

\newpage
\section{A matching vacuum and two-particle state}
For a symmetric wavefunction $f$ set
\[
 |f\rangle=2^{-1/2}\iint f(p,q)b_p^\dagger b_q^\dagger|0\rangle\,
 \dd\mu_p\dd\mu_q .
\]
The two contractions give $\langle f|f\rangle=\iint |f|^2$.
In this convention $A^\dagger|0\rangle$ has wavefunction $\sqrt2 K$
and $H$ acts by $S$ on that sector. Put
\begin{equation}\label{trial}
 g=K/S,\qquad f=\sqrt{E/I}\,g,\qquad
 \Psi_\e=\sqrt{1-EJ/I}\,|0\rangle+|f\rangle .
\end{equation}
Here $\langle f|f\rangle=EJ/I=O(\e\ell^2)$ and
$\langle f|H|f\rangle=(E/I)\iint K^2/S=E$. Thus \eqref{trial} is
normalized for sufficiently small widths and spends the exact budget.
For each positive width the two frequency sums control the individual
energies because their sum is $S$. Rapid decay of $F$ and its derivatives,
with $m>0$, gives a Schwartz wavefunction in Cartesian momenta.
The two-point correction is smooth, so the trial state is Hadamard.

Since $\langle 0|A|f\rangle=\sqrt{2EI}$, the contribution from pairing is
\begin{equation}\label{pair}
 -2\sqrt{2EI}\sqrt{1-EJ/I}
 =-2\sqrt{2EP/\e}+O(\sqrt{\e}\,\ell^2)
\end{equation}
by \eqref{sizes}. It remains to bound the positive cost of this state.
The two equal one-body contributions and $|D(p,k)|\le a(p)a(k)$ give
\begin{equation}\label{cost}
 0\le 2\av{\mathrm d\Gamma(D)}_{\Psi_\e}
 \le \frac{4E}{I}\int\left(\int a\,|g(p,q)|\,\dd\mu_p\right)^2\dd\mu_q .
\end{equation}
Retain the second momentum in $S\ge b+b'$. Split the decay in $L(a+a')$
between the two legs, extend the positive majorant to the full quadrant
and absorb $\int_0^\infty a^2(1+La)^{-N}\dd a$ into a constant for $N>3$.
With $x=\e b$ the inner integral in \eqref{cost} is bounded by
\[
 C_N a'(1+La')^{-N}G_N(\e b'),\qquad
 G_N(z)=\int_0^\infty\frac{\dd x}{(x+z)(1+x+z)^N}.
\]
For $0<z<1$, splitting at $x+z=1$ gives
$G_N(z)\le\log(1/z)+1/N$. For $z\ge1$, $G_N(z)\le z^{-N}/N$.
Hence $G_N\in L^2(0,\infty)$. The outer integral in \eqref{cost}
is at most $C/\e$ by changing variable to $\e b'$. The entire
positive term is $O(E/(\e I))=O(1)$.

Combining this trial value with \eqref{lower} proves
Theorem~\ref{main}.\hfill$\square$

\newpage
\section{Crossover normalization and exact core relation}\label{crossover-normalization-and-exact-core-relation}

Use shell variables \(a=(\omega+p_z)/2\), \(b=(\omega-p_z)/2\), and the measure derived in the fixed-energy proof. Set \(x=La\), \(y=\varepsilon b\), \(\delta=\varepsilon/L\). The shell measure is \(d\nu/(L\varepsilon)\), \(d\nu=(2\pi)^{-3}dx\,dy\,d\theta\) and \(\Omega_\delta=\{x,y>0:4xy>(mL)^2\delta\}\times S^1\). Embed its Fock space by adjoining vacuum in the orthogonal complement in the full quadrant \(\Omega\). Take the unitary wavefunction pullback with factor \((L\varepsilon)^{-1/2}\). Derivation from the two differentiated legs gives the same factor \(L^{-3}\varepsilon^{-1}\) on both number and pairing kernels; unlike the objective, cost is rescaled as \(\varepsilon H\).

\paragraph{Reduction to a common domain.}
On the full quadrant write \(D(p,q)=xx'F(x-x')F(y-y')\) and \(K(p,q)=xx'F(x+x')F(y+y')\). Let \(A\) be pair annihilation with kernel \(K\) and put \(B=2d\Gamma(D)-A-A^*\), \(Y=d\Gamma(y)\), \(X=d\Gamma(x)\). Write \(\mathcal C(U)\) for finite mixtures of normalized finite-particle vectors whose symmetric sectors have smooth compact support in the interior of \(U^n\). Coherence between sectors is allowed, and vacuum is included. Here and below these expressions denote quadratic forms on the specified core. We have
\begin{align*}
 L^3\varepsilon M_\varepsilon(\kappa/\varepsilon)
 &=\inf_{\mathcal C(\Omega_\delta),\,\langle Y+\delta X\rangle\le\kappa}\langle B\rangle,qquad
 V(\kappa)&=\inf_{\mathcal C(\Omega),\,\langle Y\rangle\le\kappa}\langle B\rangle.
\end{align*}
For the nontrivial direction of the first equality, hold the width fixed and independently convolve each differentiated field leg in physical spacetime with a real even nonnegative smooth approximate identity. Its multiplier satisfies \(|r|\le1\). Regulated expectations are continuous in the physical energy form norm because \(H\ge mN\) and the smeared single-leg norms are uniformly finite on the compact sample. Approximate a purification by finitely many compact smooth momentum sectors, filling with vacuum if necessary to enforce the exact physical cap. Realize the multiplier by the canonical contraction dilation \(f\mapsto(rf,\sqrt{1-r^2}f)\) with a vacuum ancilla; this lowers the mean energy and multiplies every Wick leg by \(r\) without an additive vacuum term. The reduced state retains the common compact support in each occupied momentum variable and the original particle-number cutoff. On this truncated space each compressed Wick kernel is Hilbert--Schmidt, the corresponding Wick forms are bounded, and the compressed energy is bounded. Spectral truncation of the density matrix, with missing probability assigned to vacuum, followed by smooth compact approximation of its finitely many retained vectors, therefore converges in both expectations. If the approximant exceeds the cap, retain the fraction of it given by the cap divided by its mean and fill with vacuum, as before. Remove the regulator in the original state's smooth vacuum difference. The reverse inequality uses that core expectations themselves are Hadamard. No approximation uniform over a cap ball is required.

For the limit, the physical core competitors obey the ambient cap. In the reverse direction each fixed compact-sector competitor for the ambient problem lies in the positive-mass shell for small enough \(\delta\). Replace it by a vacuum mixture of retained fraction \(\min(1,\kappa/\langle Y+\delta X\rangle)\), with the fraction equal to one at zero denominator. This fraction tends to one. Take the width limit for the fixed comparator before taking the infimum; no minimizing state or compactness at the soft edge is asserted.

\section{The small scaled cap}\label{the-small-scaled-cap}

On the ambient quadrant the two-leg weighted integral is \[
 \iint\frac{K(p,q)^2}{y+y'}\,d\nu_p\,d\nu_q=C_h.
\] Indeed, in the sum variables \(x+x'\) and \(y+y'\) the inner integrals respectively give \((x+x')^5/30\) and \(y+y'\), with angular factor \((4\pi^2)^{-2}\). The squared denominator would instead leave a logarithmic divergence at zero. No uncut trial uses that squared-denominator integral.

\paragraph{A uniform lower bound.}
Compress first to any real orthonormal smooth compact mode family. The two real forms \(D-K\) and \(D+K\) are positive, by the \(h(s)h(t)\) averages of twice the outer products of \(x\sin(xs+yt)\) and \(x\cos(xs+yt)\), respectively. For canonical coordinates \(c_i=(Q_i+iP_i)/\sqrt{2}\) write \(U_{ij}=\langle Q_iQ_j\rangle\), \(T_{ij}=\langle P_iP_j\rangle\). These are uncentered real matrices. The exact expressions are \[
 \langle B\rangle=\operatorname{tr}[(D-K)U+(D+K)T-D],\qquad
 \langle Y\rangle=\tfrac12\operatorname{tr}[y(U+T-I)].
\] For real vectors \(a,b\) the norm of \((a\cdot Q+i b\cdot P)\) gives \(a^TUa+b^TTb-a^Tb\ge0\), hence \(U>0\) and \(T\succeq U^{-1}/4\). Substituting the latter lower matrix decreases both displayed expressions. Diagonalize \(U\) alone over the reals, with mode basis \(w_i\) and eigenvalues \(u_i\). Set \(v_i=1/(4u_i)\), \(n_i=(u_i+v_i-1)/2\), \(m_i=(u_i-v_i)/2\). Then \(|m_i|=\sqrt{n_i(n_i+1)}\). The reduced objective equals twice the sum of $D_{ii}n_i-K_{ii}m_i$, and the reduced cost is $\sum_i y_{ii}n_i$. The terms linear in \(n_i\) in \(D_{ii}n_i-K_{ii}m_i\) are nonnegative by \(D\pm K\succeq0\). The residual \(r_i=m_i-\operatorname{sgn}(m_i)n_i\) satisfies \(r_i^2\le n_i\). With \(R(p,q)=\sum_i r_i w_i(p)w_i(q)\) orthogonality in the other leg gives \[
 \iint(y+y')|R|^2\,d\nu_p d\nu_q=2\sum_i y_{ii}r_i^2\le 2\langle Y\rangle .
\] Cauchy--Schwarz yields \(\langle B\rangle\ge-2\sqrt{2C_h\langle Y\rangle}\). Each fixed core state is approximated by such mode families inside a common interior compact box at fixed sector cutoff, with bounded compressed kernels and charge. The bound is independent of the box, mode count and cutoff. It therefore applies to all core competitors, without a particle-number restriction on a minimizing sequence.

\paragraph{Sharpness with cutoffs.}
Choose increasing interior smooth cutoffs \(0\le\chi_j\le1\) tending to one. Set \[
f_j(p,q)=\frac{\chi_j(p)\chi_j(q)K(p,q)}{y+y'}.
\] Put \(P_j=\langle K,f_j\rangle\), \(H_j=\int(y+y')f_j^2\), \(G_j=\int(x+x')f_j^2\), \(N_j=\|f_j\|_2^2\), and \(D_j=\langle f_j,(D\otimes1)f_j\rangle\), using the same pair measure. The first two tend to \(C_h\). For fixed sufficiently large \(j\) choose \(t=\sqrt{\kappa/(H_j+\delta G_j)}\) and the normalized vector \[
 \Psi=(1-t^2N_j)^{1/2}\Omega_0+
 \frac{t}{\sqrt2}\iint f_j(p,q)c_p^*c_q^*\Omega_0\,d\nu_p d\nu_q .
\] This fits the exact physical shell for small enough \(\delta\) and has rescaled cost exactly \(\kappa\). Its objective is \(4t^2D_j-2\sqrt2\,t(1-t^2N_j)^{1/2}P_j\). First take \(\kappa\to0\) with fixed \(j\) and \(\delta\to0\) (allowing \(\delta=0\) for the ambient problem), then send \(j\to\infty\). Together with the uniform lower estimate this proves both small-cap limits. Convexity follows by mixing trial states, and \(V\) is nonincreasing by inclusion. Strict negativity at every \(\kappa>0\) follows from the small-cap asymptote and monotonicity.

\section{A finite cap stays above the uncapped bottom}\label{a-finite-cap-stays-above-the-uncapped-bottom}

Write $b[\psi]=\langle\psi,B\psi\rangle$ and let $V_\infty$ be its infimum over normalized core vectors. Mixtures have the same infimum. We first bound this number, then show that approaching it forces a local correlation to vanish. A finite energy budget prevents this for a suitable pair of probes.

\paragraph{Half-plane identity.}
Use \(S=(-1,1)^2\), \(w=h\otimes h\), \(r=\sqrt w\) and the plane field \(L(f)=a(v_f)+a^*(v_f)\) with \(v_f=-ix\int f(z)e^{ip\cdot z}dz\). Extend the field complex linearly by \(L(f)=a(v_{\bar f})+a^*(v_f)\), with antilinear annihilation. For \(T(k)=L(re^{ik\cdot z})\) this gives \(T(-k)=T(k)^*\). On the core, Fourier inversion of the symmetric vacuum-subtracted two-point difference, equivalently the scalar-commutator Fourier resolution, gives \[
 b[\psi]+C\|\psi\|^2=2\int_{k_1+k_2>0}\|T(k)\psi\|^2\frac{d^2k}{(2\pi)^2},
 \qquad C=2\int_{k_1+k_2>0}\!\int x^2|\widehat r(k+p)|^2\,d\nu_p\frac{d^2k}{(2\pi)^2}.
\] The integral is finite by rapid decay: on the indicated half-space, \(|k+p|\) bounds \(|p|\) and \(|k|\) up to constants. This proves \(V_\infty\ge-C\). Every core state has finite mean \(Y\), so monotone \(V(\kappa)\) tends to \(V_\infty\) by inclusion of each particular finite-cost trial for all sufficiently large caps.

\paragraph{Exterior field and local shifts.}
For real \(g\in C_c^\infty((1,\infty)^2)\), set \(G=L(g)\). The vacuum kernel off both coordinate diagonals is \(2(2\pi)^{-2}(s-s')^{-3}(t-t')^{-1}\) by Abel damping; it is real, hence \(G\) commutes strongly with real fields supported on a neighborhood of \(\overline S\). For an interior smooth compact momentum packet \(u\), let \(K_u=a(u)+a^*(u)\) and \(d_u=i[K_u,L(\cdot)]\). Restrict to \(\int g d_u=0\) so that the quadratures strongly commute. These shifts are dense on \(\overline S\) in the uniform-all-derivatives topology. Indeed a real continuous annihilator pulls back to a finite-order compactly supported distribution \(m\) on \(\overline S\). The annihilation on the single constraint kernel gives \(m(d_u)=\lambda\int gd_u\) for all unrestricted \(u\). Test with \(u\) and \(iu\) in the constant angular channel to conclude that \(x\widehat{m-\lambda g}\) vanishes on the open quadrant. Analyticity and disjoint supports give \(m=0\). For every real interior test \(f\), this gives \(wd_{u_j}\to f\) in test-function topology by approximating the zero extension of \(f/w\). Also \(\int w d_{u_j}^2\to J_f=\int_S f^2/w\).

\paragraph{Comparison with the core infimum.}
For a normalized core vector, use \(P=\sin(\tau G)/\tau\) and the trial \(U_a=\exp(-ia P K_u)\). The fields on the support of \(w\) shift by \(aP d_u\). To justify using the unrestricted \emph{core} infimum, diagonalize the two commuting quadratures as real position multipliers in their at most two complex packet modes. The phase preserves Schwartz space there, so Hermite truncations converge in the norm of \(N+1\) and of \(d\Gamma(1+x^2+y^2)^{1/2}\). For the latter use the inequality \(M\le2QMQ+2(1-Q)M(1-Q)\) as forms, with \(M=1+x^2+y^2\) and \(Q\) the packet projection. The initial complement has finite sectors and finite weighted norm; the phase acts only on the packet factors. Smooth compact approximation at fixed particle number returns to the core. This controls \(b\) by \(D\le C' x^2\) via Plancherel and the Hilbert--Schmidt norm of the pair kernel via Schwartz decay in the positive frequency sums. For the resulting core approximants \(\psi_j\to U_a\psi\), the half-plane identity makes \(T(k)\psi_j\) Cauchy in \(L^2\) of the half-plane, and the particle norm bound gives convergence at each fixed \(k\) to \(T(k)U_a\psi\). Hence this is the actual \(L^2\) limit; no formal substitution at a point field is needed.

By the Weyl translation identity for fields in the sampling neighborhood, \(U_a^*T(k)U_a=T(k)+a\sigma_u(k)P\), where \(\sigma_u(k)=\int r(z)d_u(z)e^{ik\cdot z}dz\). This identity acts on the vectors just controlled by the particle norm. The squared scalar shift is even in \(k\), and the real cross integrand is also even because \(\sigma_u(-k)=\overline{\sigma_u(k)}\), \(T(-k)=T(k)^*\), and \(P\) commutes with each real component of the local field. Thus twice the half-plane integral equals the full-plane integral for both differences. Parseval gives the cross term \(2a\operatorname{Re}\langle L(wd_u)\psi,P\psi\rangle\) and the shift energy \(a^2\|P\psi\|^2\int w d_u^2\). Comparing the graph approximants to the unrestricted core bottom therefore gives \[
 V_\infty\le b[\psi]+2a\operatorname{Re}\langle L(wd_u)\psi,P\psi\rangle
               +a^2\|P\psi\|^2\int w d_u^2 .
\] Density of constrained shifts and the discriminant give \(|\operatorname{Re}\langle L(f)\psi,P\psi\rangle|^2\le J_f\|P\psi\|^2(b[\psi]-V_\infty)\). Sum over the finite mixture using Cauchy--Schwarz, and pass \(P\to G\) in state mean square. This last step holds for the exterior probes below because a packet \(v\) with \(v/\sqrt y\in L^2\) has occupation bounded by \(\langle Y\rangle\|v/\sqrt y\|^2\), with an extra \(\|v\|^2\) for creation.

\paragraph{A correlation that survives the cap.}
Take four fixed nonzero nonnegative smooth bumps: \(a_0\) in \((-1/2,1/2)\), \(b_0\) in \((2,3)\), \(\alpha\) in \((-2,-1)\) and \(\beta\) in \((1,2)\). For \(0<\eta<1/2\) choose \(f=a_0(s)\eta^{-1/2}\alpha'((t-1)/\eta)\) and \(g=b_0(s)\eta^{-1/2}\beta'((t-1)/\eta)\). Their packet norms squared are \(O(1)\), and inverse-\(y\)-weighted norms squared are \(O(\eta)\) by Fourier scaling and the zero at zero frequency. Their vacuum pairing \(c_*\) is nonzero and independent of \(\eta\): scaling cancels the inverse \(t\) separation, and two integrations by parts replace that kernel on the disjoint supports by \(-2/(u-v)^3\), of fixed sign. Hence the number and anomalous CCR bounds give \(|\langle L(f)G\rangle-c_*|\le C_1(\sqrt{\kappa\eta}+\kappa\eta)\) and \(\langle G^2\rangle\le C_2(1+\kappa\eta)\). For each fixed cap choose \(\eta=\eta_0/(1+\kappa)\) with \(\eta_0\) fixed sufficiently small. Since \(0<J_f<\infty\) at this fixed \(\eta\), the discriminant implies a strictly positive uniform gap to \(V_\infty\). Indeed, take $\eta_0$ so that the error is at most $|c_*|/2$. The bound for every such mixture then gives
\[
 V(\kappa)-V_\infty\ge
 \frac{|c_*|^2}{4J_f C_2(1+\eta_0)}>0 .
\]
Here $J_f$ depends on the cap through the distance to the boundary. This argument gives no sharp rate at large cap.

Strict monotonicity now follows from convexity. Given finite
$0\le\kappa_1<\kappa_2$, choose $\kappa_3>\kappa_2$ with
$V(\kappa_3)<V(\kappa_2)$, possible by the strict gap and convergence to
the bottom. Convexity at $\kappa_2$ between $\kappa_1$ and $\kappa_3$
implies $V(\kappa_1)>V(\kappa_2)$.

\section{Interpretation and scope}
The two-particle probability in \eqref{trial} tends to zero. The mean
energy remains fixed because the two-particle component reaches
increasingly high laboratory energies. Its interference with the vacuum
is linear in its amplitude. The factor $S^{-1}$ in the wavefunction
matches the two-leg weight in the lower bound, fixing the same
coefficient on both sides. The positive cost is bounded on this family.
For general admissible states only its sign was needed.

The distinction from a fixed second moment can be quantified.
Put $p_2=EJ/I$. Since $H$ annihilates the vacuum, Cauchy--Schwarz on
the two-particle sector gives
\[
 \av{H^2}_{\Psi_\e}\ge E^2/p_2=EI/J\longrightarrow\infty .
\]
Thus even a fixed positive upper bound on the second moment would
eventually exclude this family. A transverse average or constraints on
total momentum would also change the optimization problem.

The mass threshold affects the allowed length at fixed $r$ in
\eqref{ratio}. The integrated deficit estimate explains the absence of
$m$ from the leading term at fixed positive mass. The factor
$\sqrt{E/\e}\,L^{-3}$ has dimension length to the power $-4$,
as required by the normalized average.

\subsection*{Comparison with null energy inequalities}
Fliss and Freivogel \cite[Sec.~3.3, Eqs.~(3.26)--(3.30)]{FF}
analyze double smearing for a family of squeezed states. On exchanging
the two null labels to align their stress component with ours, the
four-dimensional width factor in their Eq.~(3.30) is $L^{-3}\e^{-1}$.
The transverse cutoff in their Eq.~(3.28) restricts a different
physical quantity from the mean of the laboratory Hamiltonian.

Fliss, Freivogel and Kontou \cite[Eqs.~(48)--(52)]{FFK} derive a
state-independent bound with $\delta_-=L$, $\delta_+=\e$ and
$\gamma^2=m^2L\e$ in our conventions. Its width prefactor is again
$L^{-3}\e^{-1}$. In that inequality the Fourier transform acts on the
sampling amplitude $\sqrt{h_Lh_\e}$. In \eqref{wick} the transforms
come directly from the density $h_Lh_\e$.
Optimizing an auxiliary boost in a state-independent inequality does
not impose the constraint $\av H\le E$.

The higher-dimensional construction of Fliss and Rolph
\cite[Sec.~3]{FR} gives state-independent bounds with integration over
the transverse directions. Equation~\eqref{obs} keeps a single
transverse point. The transverse integral does not determine that
pointwise-in-transverse-position average for arbitrary states.
These comparisons delimit the question studied here. We make no
claim of priority.

Theorem~\ref{main} concerns only the stated first-moment constraint.
The trial family need not obey a hard spectral cutoff. The result
does not establish a sharp law under such a cutoff, for varying mass
or for general quantum field theories. Theorem~\ref{scaled} addresses only the two stated scaling limits, with no uniform additive error.

\section*{Declarations}
\noindent\textbf{Funding.} None. \quad
\textbf{Conflicts of interest.} None.

\noindent\textbf{Data availability.} The derivations are in the article. The supplement checks selected algebraic identities. No empirical data were used.

\noindent\textbf{AI assistance.} The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.

\end{document}